\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{8dcfc82cd0d44f6106e9c9a9abf847cd34e2026fa128c7ee5eefbb6a664f4c52}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\title{Primitive divisors of $n^2+1$ and $n^2+3$ and squarefree values of $(x^2+1)(x^2+3)$ with few prime factors}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Primitive divisors of $n^2+1$ and $n^2+3$ and squarefree values of $(x^2+1)(x^2+3)$}

\hypersetup{
  pdftitle={Primitive divisors of n\textasciicircum 2+1 and n\textasciicircum 2+3 and squarefree values of (x\textasciicircum 2+1)(x\textasciicircum 2+3) with few prime factors},
  pdfauthor={Yifeng Li},
  pdfsubject={For b in \{1,3\} and large x, more than 0.557x of the integers n <= x have a primitive divisor of n\textasciicircum 2+b, also as a new prime factor above KN in dyadic windows, and more than 0.557x have arctan n irreducible, also against multiples of arctan n and pi/2. For large x, more than 0.13393x of the n <= x have primitive divisors of both n\textasciicircum 2+1 and n\textasciicircum 2+3. For large N, at least (1-250 delta)N/(250000 (log N)\textasciicircum 2) of the x in [N,2N) give squarefree (x\textasciicircum 2+1)(x\textasciicircum 2+3) prime to a set of primes between N\textasciicircum (1/11) and N\textasciicircum (6/11) of reciprocal sum delta, with at most 5 prime factors in each factor and 7 in all. All statements are proved in Lean 4.},
  pdfkeywords={primitive divisors, quadratic polynomials, arctangent relations, squarefree values, almost primes, sieve methods, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For $b\in\{1,3\}$ and large $x$, more than $0.557x$ of the integers $n\le x$ have a primitive divisor of $n^2+b$, also as a new prime factor above $KN$ in dyadic windows, and more than $0.557x$ have $\arctan n$ irreducible, also against multiples of $\arctan n$ and $\pi/2$. For large $x$, more than $0.13393x$ of the $n\le x$ have primitive divisors of both $n^2+1$ and $n^2+3$. For large $N$, at least $(1-250\delta)N/(250000(\log N)^2)$ of the $x\in[N,2N)$ give squarefree $(x^2+1)(x^2+3)$ prime to a set of primes between $N^{1/11}$ and $N^{6/11}$ of reciprocal sum $\delta$, with at most $5$ prime factors in each factor and $7$ in all. All statements are proved in Lean~4.
\end{abstract}


This note registers the three theorems of batch \texttt{B0141} of \cite{clarelab2026math}. They
give lower bounds for the number of $n$ for which $n^2+1$ or $n^2+3$ has a primitive divisor, and
for the number of squarefree values of $(x^2+1)(x^2+3)$ with few prime factors. Each theorem below
states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

Throughout, $\log$ is the natural logarithm, $\Omega(m)$ is the number of prime factors of $m$
counted with multiplicity, and \enquote{for every sufficiently large $N$} means that there is
$N_0$ such that the statement holds for every $N\ge N_0$. For $b,X,n\in\N$ we say that $n^2+b$ has a
\emph{new prime factor above $X$} if there is a prime $p>X$ with $p\mid n^2+b$ and $p\nmid m^2+b$
for every integer $m$ with $0\le m<n$. A \emph{primitive divisor} of $n^2+b$ is an integer $d>1$ with
$d\mid n^2+b$ and $\gcd(d,m^2+b)=1$ for every integer $m$ with $1\le m<n$.

\begin{theorem}[Primitive divisors of $n^2+1$ and of $n^2+3$, and irreducible arctangents, for more than $0.557x$ of the $n\le x$]\label{thm:single}
\leavevmode
\begin{enumerate}
\item Let $b\in\{1,3\}$. For every integer $K\ge4$ and every sufficiently large integer $N$, at
  least $0.5571N$ integers $n$ with $N\le n<2N$ are such that $n^2+b$ has a new prime factor above
  $KN$.
\item Let $b\in\{1,3\}$. For every sufficiently large real $x$, more than $0.557x$ integers $n$
  with $1\le n\le x$ are such that $n^2+b$ has a primitive divisor.
\item For every sufficiently large real $x$, more than $0.557x$ integers $n$ with $1\le n\le x$
  satisfy
  \[
    k\arctan n\ne j\,\frac{\pi}{2}+a_1\arctan m_1+\dots+a_r\arctan m_r
  \]
  for all integers $k\ge1$, $j\in\Z$, $r\ge0$, $a_1,\dots,a_r\in\Z$ and integers $m_1,\dots,m_r$
  with $0\le m_i<n$ for all $i$.
\item For every sufficiently large real $x$, more than $0.557x$ integers $n$ with $1\le n\le x$
  satisfy $\arctan n\ne a_1\arctan m_1+\dots+a_r\arctan m_r$ for all integers $r\ge0$,
  $a_1,\dots,a_r\in\Z$ and $m_1,\dots,m_r$ with $1\le m_i<n$ for all $i$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Simultaneous primitive divisors of $n^2+1$ and $n^2+3$ for more than $0.13393x$ of the $n\le x$]\label{thm:simultaneous}
\leavevmode
\begin{enumerate}
\item For every sufficiently large integer $N$ and every integer $K$ with $K\ge4$ and
  $K^3\le\log N$, at least $0.133932N$ integers $n$ with $N\le n<2N$ are such that both $n^2+1$
  and $n^2+3$ have a new prime factor above $KN$.
\item For every sufficiently large integer $N$ and every integer $X$ with $X\ge N$ and
  $544X\le N\log N$, more than $0.132N$ integers $n$ with $N\le n<2N$ are such that both $n^2+1$
  and $n^2+3$ have a new prime factor above $X$.
\item For every sufficiently large real $x$, more than $0.13393x$ integers $n$ with $1\le n\le x$
  are such that both $n^2+1$ and $n^2+3$ have a primitive divisor.
\end{enumerate}
\end{theorem}

\begin{theorem}[Squarefree values of $(x^2+1)(x^2+3)$ with at most $5$ prime factors in each factor and $7$ in all, free of any set of primes of small reciprocal sum]\label{thm:squarefree}
For every sufficiently large integer $N$ and every finite set $S$ of primes $p$ with
$N^{1/11}<p<N^{6/11}$, put $\delta=\sum_{p\in S}1/p$ and let $A_N(S)$ be the number of integers $x$
with $N\le x<2N$ such that $(x^2+1)(x^2+3)$ is squarefree and divisible by no prime of $S$,
$\Omega(x^2+1)\le5$, $\Omega(x^2+3)\le5$ and $\Omega(x^2+1)+\Omega(x^2+3)\le7$. Then
\[
  (1-250\delta)\,N\le250000\,(\log N)^2\,A_N(S).
\]
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:single}.} For every integer $b$ with $-b$ not a square,
\cite[Corollary~1.5, p.~4]{MineSmooth} states that more than $0.543x$ of the integers $n\le x$ have
a primitive divisor of $n^2+b$, an integer $d>1$ dividing $n^2+b$ and coprime to the nonzero terms
$m^2+b$ with $m<n$, for sufficiently large $x$; \cite[Corollary~1.6, p.~4]{MineSmooth} states the
same bound for the number of $n\le x$ for which $\arctan n$ is not an integral linear combination
of the $\arctan m$ with $1\le m<n$. The question goes back to
\cite[Conjecture~1.5, p.~4]{EHPrimitive}, which conjectures that this number of $n\le x$ with a
primitive divisor of $n^2+b$ is asymptotic to $x\log2$ when $-b$ is not a square. New for $b=1$ and
$b=3$ are the constant $0.557$ in place of $0.543$, the counts in dyadic windows of (a), and the
relations with multiples $k\arctan n$ and $j\pi/2$ in (c).

\emph{\Cref{thm:simultaneous}.} New is the joint count: a proportion of more than $0.13393$ of the
$n\le x$ for which $n^2+1$ and $n^2+3$ both have a primitive divisor, with the dyadic counts of (a)
and (b).

\emph{\Cref{thm:squarefree}.} For a square-free polynomial $H\in\Z[x]$ of degree $h$ with $\kappa$
irreducible factors, each of degree at most $3$, and no fixed prime divisor,
\cite[Theorem~1.1, p.~2]{BBSquarefree} gives a lower bound of order $x/(\log x)^{\kappa}$ for the
number of $n\le x$ with $H(n)$ square-free and $\Omega(H(n))\le r$, for the admissible values of $r$
in \cite[Table~1, p.~2]{BBSquarefree}, which lists $r=7$ for $h=4$ and $\kappa=2$. New for
$(x^2+1)(x^2+3)$ are the bounds $\Omega\le5$ for each factor beside the bound $7$ for the product,
the explicit constant and the exclusion of the primes of $S$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0141} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0141}{\texttt{\rev}}. The file
\path{batches/B0141/B0141/Statements/Main.lean} defines primitive divisors and new prime factors
above a bound as \texttt{B0141.Statements.HasPrimitiveDivisor} and
\texttt{B0141.Statements.HasNewPrimeFactorAbove}, the two conditions on arctangents in
\cref{thm:single}(c) and (d) as \texttt{B0141.Statements.StronglyIrreducible} and
\texttt{B0141.Statements.ArctanIrreducible}, the condition on $x$ in \cref{thm:squarefree} as
\texttt{B0141.Statements.SquarefreeWithFewFactors}, and the statements of
\cref{thm:single,thm:simultaneous,thm:squarefree} as the propositions
\texttt{B0141.Statements.PrimitiveDivisorDensity},
\texttt{B0141.Statements.SimultaneousPrimitiveDivisors} and
\texttt{B0141.Statements.SquarefreeFewFactors}. The file \path{batches/B0141/B0141/Verify.lean}
proves them as the theorems \texttt{B0141.R0343}, \texttt{B0141.R0344} and \texttt{B0141.R0345}
and prints their axioms. Each of the three theorems depends on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. The batch is built with Lean~4 version~4.36.0 and
Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}